\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{033}
\newcommand{\PLversion}{1.0.0}
\newcommand{\paperlink}{https://github.com/troytsv/project-lemma/blob/regular-nut-graphs-odd-order-v1.0.0/problems/033-regular-nut-graphs-odd-order}
\ifdefined\XeTeXversion
\newcommand{\tone}[2]{#2}

\DeclareFontFamily{TU}{plcode}{}\DeclareFontShape{TU}{plcode}{m}{n}{<-> "[lmmono10-regular]"}{}

\else
\usepackage{xcolor}
\let\tone\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{clay}{HTML}{AA3926}
\fi
\newcommand{\ringmark}{\qbezier(8,0)(8,8)(0,8)\qbezier(0,8)(-8,8)(-8,0)\qbezier(-8,0)(-8,-8)(0,-8)\qbezier(0,-8)(8,-8)(8,0)}
\hypersetup{
  pdftitle={Regular Nut Graphs of Odd Order with Two Vertex Orbits and Three Edge Orbits},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={Prescribed regular degrees, exact counts in two families and limiting frequencies},
  pdfkeywords={nut graphs, regular graphs, edge orbits, least prime factor, natural density}}
\newcommand{\tabcap}[2]{\par\smallskip\noindent\refstepcounter{table}\label{#1}{\small\textbf{Table \thetable.} #2\par}\medskip}
\newcommand{\figcap}[2]{\par\smallskip\noindent\refstepcounter{figure}\label{#1}{\small\textbf{Figure \thefigure.} #2\par}\medskip}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\title{Regular Nut Graphs of Odd Order with\\Two Vertex Orbits and Three Edge Orbits}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{21 December 2026}
\newcommand{\subjects}{\PLsubjects{nut graphs, regular graphs, edge orbits, least prime factor, natural density}{05C25, 05C50, 05C30, 11N37}}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\least}{\ell}
\newcommand{\num}{A}
\newcommand{\good}{G}

\newcommand{\ii}{\mathrm i}
\begin{document}
\maketitle

\begin{abstract}
For almost every odd order $n$, the least degree of a regular nut graph with two vertex orbits and three orbits of undirected edges under the full automorphism group is twice the least prime factor of $n$. We take natural density among positive odd integers. For each fixed positive even degree, existence agrees outside a set of density zero with having a prime factor in common with the order. Among odd multiples of seventeen, degree $34$ occurs with limiting proportion one and is least with limiting proportion $384/1001$. Fix a positive integer-valued function $f(n)=o(n^2)$ and a degree bound. At almost every odd order $n$, each allowed degree up to that bound, as well as the least degree, has at least $f(n)$ isomorphism classes. We count the successful step pairs in two constructions and recover them from the unlabelled graph for fixed auxiliary data. Degree six occurs exactly at three times an odd composite number.
\end{abstract}
\subjects

\section{Degrees at odd orders}

A \emph{nut graph} is a finite simple graph whose real adjacency matrix has a one-dimensional kernel spanned by a vector with no zero entry. The neighbour sums of that vector vanish. For a nonnegative integer $d$, write $\num_d(n)$ for the number of isomorphism classes of $d$-regular nut graphs on $n$ vertices with exactly two vertex orbits and three edge orbits. We use undirected edges and the full automorphism group throughout. Let $M(n)$ be the least $d$ with $\num_d(n)>0$, or $\infty$ if there is none. Write $\least(n)$ for the least prime factor of $n>1$.

The two vertex orbits carry different kernel values at odd order. Regularity then forces \emph{every} vertex to have the same number $k$ of neighbours in a given orbit of size $m$. Thus $nk=dm$. As we show in Section~\ref{sec:obstruction}, a necessary condition is
\begin{equation}\label{eq:admissible}
 d>0,\qquad 2\mid d,\qquad \gcd(n,d)>1 .
\end{equation}
Call $d$ \emph{admissible} at $n$ when~\eqref{eq:admissible} holds. For any fixed degree bound this test describes all the possibilities at almost every odd order. We sample $1,3,\ldots,2X-1$ with equal weights. An assertion holds at almost every odd order if the proportion of exceptions tends to zero as $X$ tends to infinity.

\begin{theorem}\label{thm:typ}
Fix nonnegative integers $D,k,L$. Given $\varepsilon>0$, there is a $c>0$ such that, for every sufficiently large $X$, all but at most $\varepsilon X$ of the first $X$ odd orders $n$ have $n>1$ and satisfy the following three conclusions simultaneously.
\begin{enumerate}
\item For $d\le D$, $\num_d(n)>0$ exactly when $d$ is admissible. In that case $\num_d(n)\ge c n^2$.
\item $M(n)=2\least(n)$ and $\num_{M(n)}(n)\ge c n^2$.
\item There are at least $k$ distinct degrees $d>L$ with $\num_d(n)\ge c n^2$.
\end{enumerate}
\end{theorem}

In particular, fix a function $f$ from the positive integers to the positive integers with $f(n)=o(n^2)$. Replacing $cn^2$ throughout by $f(n)$ gives a statement for almost every odd $n$. Indeed, once $c$ has been chosen, $f(n)\le cn^2$ except for finitely many $n$. The constant $c$ in the theorem may depend on $\varepsilon$. We do not obtain a single positive $c$ on a set of density one.

\begin{theorem}\label{thm:six}
For odd $n$ and $d\le8$, $\num_d(n)>0$ if and only if $d=6$ and $n=3uv$ with $u,v$ odd and at least three.
\end{theorem}

Thus the first order for degree six is $27$. At order $3p$ for an odd prime $p$ the common divisor test for degree six succeeds, but there is no such graph. In comparison, the following limits disregard density-zero exceptions. We use $\Pr$ for limiting proportions in the stated sample, and $\varphi$ for Euler's totient.

\begin{corollary}\label{cor:frequencies}
Among odd orders,
\begin{align}
 \Pr(\num_d(n)>0) &= 1-\frac{2\varphi(d)}{d}
      &&(d>0\ \text{even}),\label{eq:each}\\
 \Pr(M(n)>2D) &= \frac{2\varphi(D!)}{D!} &&(D\ge2).\label{eq:tail}
\end{align}
Exactly the positive even degrees having an odd prime factor occur at some odd order. For any fixed odd prime $p$, sampling $n$ among odd numbers gives
\begin{equation}\label{eq:fixed}
 \Pr(M(pn)=2p)=\frac{2\varphi((p-1)!)}{(p-1)!}.
\end{equation}
\end{corollary}

For example, among odd multiples of $17$ the degree $34$ is available with probability one, and is the least possible with probability $384/1001$. Theorems~\ref{thm:base} and~\ref{thm:lift} below give explicit constructions. In particular there are at least $r^2/40$ nonisomorphic examples of degree $34$ at order $289r$ for every odd $r\ge5$.

\paragraph{Related work.}
Ba\v{s}i\'c, Fowler and Pisanski~\cite[Conjecture~24]{bfp} ask whether every nonprime order at least nine admits a nut graph with these orbit counts. They impose no degree restriction. They also suggest studying prescribed degrees~\cite[p.~34]{bfp}. Ba\v{s}i\'c and Damnjanovi\'c~\cite{bd} determine the possible pairs of orbit counts when the order can vary. For regular nut graphs with no orbit conditions, Fowler et al.~\cite[Theorem~7]{regular} find every order from twelve onwards at degree six.

Rozman and \v{S}parl~\cite{rs} describe the two orbits at odd orders, give a general construction from permutation groups and investigate a particularly effective choice of mixed edges. In this choice a vertex in one part is joined to a vertex in the other exactly when they have the same index. Their Proposition~12 (Proposition~4.2 of the preprint) already supplies extensive families with unequal degrees. We make no priority claim for density-one existence without regularity. We show below that equality of indices as the mixed rule is impossible in the regular problem, even after reindexing. Our mixed edges use two opposite displacements and retain enough information to recover both parameters.

Earlier papers in this series cover the odd orders $19n$ for $n\ge3$~\cite{nineteen}, the 66 orders from Table~5 of~\cite{rs} by explicit constructions~\cite{sixtysix}, and sharp bounds on the maximum degree at orders $17p$ under specified conditions~\cite{seventeen}. Minimizing the common degree is a different question from bounding the maximum degree when the orbits can have different valencies. For example, the graph on $119$ vertices in~\cite[Figure~1]{seventeen} has degrees $16$ and $18$. It does not contribute to any $\num_d(119)$.

\paragraph{Proof plan.}
After the degree-six argument, we construct regular graphs with $h-1$ left labels and one right label. Two coordinates suffice for the common degree $2h$ when $h\ge5$ is odd. A third coordinate allows $h=3$ and all positive multiples of $2h$. In each case, Fourier analysis tests the kernel and a separate argument recovers the steps under arbitrary isomorphisms. A count of step pairs and a choice of bounded prime divisors then give Theorem~\ref{thm:typ}. The last section of the proof counts degree patterns at several orders together.

\section{The two parts and degree six}\label{sec:obstruction}

\subsection{The common neighbour counts}
Let a graph counted by $\num_d(n)$ have odd order. It has an edge, so $d>0$. Let $v$ span the real adjacency kernel. Any automorphism takes $v$ to a scalar multiple of itself. A real scalar of finite order is $1$ or $-1$, and the latter would interchange the positive and negative coordinates, impossible at odd order. Hence $v$ is constant on each orbit. The two values have opposite signs since each neighbour sum is zero. Every vertex sees both orbits, so the three edge orbits are precisely the two internal types and the mixed type. This is the regular case of the decomposition in~\cite[Lemma~4]{rs}.

Write the parts as $X,Y$ and the two kernel values as $\alpha,\beta$. If a vertex has $k$ neighbours in $X$, then $k\alpha+(d-k)\beta=0$. This determines $k$ independently of the vertex. Counting ordered adjacencies with target in each part gives
\begin{equation}\label{eq:count}
 nk=d|X|,\qquad n(d-k)=d|Y|.
\end{equation}
The degree $d$ is even by the handshaking lemma. Both $k$ and $d-k$ are therefore even, since $n$ is odd. They differ, since otherwise $|X|=|Y|$. Coprimality of $n$ and $d$ would imply $n\mid|X|$, proving~\eqref{eq:admissible}. In particular $d\ge 2\least(n)$.

Suppose mixed adjacency meant equality of indices assigned to the vertices in each part. Every occurring index would appear in both parts. At that index there would be exactly $k$ vertices in $X$ and $d-k$ in $Y$, forcing $n$ even. This also rules out presentations in which a subgroup gives the two parts, since two subgroup orbits must agree with the two full orbits.

\subsection{The obstruction for degree six}
The only positive even $d\le8$ with an odd prime divisor is $6$. Then the neighbour counts must be two and four. Take $X$ to be the smaller part. Equation~\eqref{eq:count} gives $|X|=m$ and $|Y|=2m$ with $n=3m$. The induced graph on $X$ consists of cycles of the same length by transitivity. In particular $m\ge3$. We show that a single cycle is impossible, excluding prime $m$.

Suppose $X$ is a cycle and identify its vertices with $\Z_m=\Z/m\Z$ in cyclic order. Each $y\in Y$ has an unordered pair of neighbours $a,b$ on that cycle. The midpoint
\[
 \mu(y)=(a+b)/2\quad\text{in }\Z_m
\]
is well defined since $m$ is odd. This is a modular midpoint, which need not lie on the shorter arc. Every symmetry of the cycle acts by a translation and possibly a sign change. Consequently $\mu$ is equivariant. Each of its fibres has size two by transitivity on $X$. The distance between $a$ and $b$ is fixed by transitivity on $Y$. Since doubling is invertible modulo $m$, the neighbours are $\mu(y)\pm c$ for a fixed $c$.

All edges inside $Y$ have the same difference of midpoints up to sign, say $\pm e$. The four internal neighbours of $y$ therefore lie over $\mu(y)+e$ and $\mu(y)-e$. Those two fibres together contain at most four vertices, so they must be distinct and filled. The two vertices above $\mu(y)$ now have identical neighbours in the whole graph. The difference of their coordinate vectors lies in the kernel and vanishes on $X$, a contradiction.

\subsection{Construction on a product of two cycles}
Let $m=uv$ with $u,v\ge3$ odd. Use three copies of $\Z_u\times\Z_v$, two called left and one right. Within either left copy use steps $(\pm1,\pm1)$ with independent signs. On the right use $(0,\pm1)$. Join each left vertex to the two right vertices at steps $(\pm1,0)$. Every degree is six. The entries $1,1,-2$ on the three copies give zero neighbour sums.

Let $Q$ sum over the two horizontal steps and $R$ over the two vertical steps on the torus. Both operators are invertible, since the eigenvalues $2\cos(2\pi j/s)$ on a cycle of odd length $s$ are nonzero. Write $f_1,f_2,g$ for the three arrays of an arbitrary kernel vector. The left equations $QRf_i+Qg=0$ imply $f_1=f_2=f$ and $g=-Rf$. The right equation becomes $R^2 f=2Qf$. At a frequency occurring in $f$, let $X$ be the vertical cosine and $Y$ the horizontal one. Then $X^2=Y$. Since the roots of unity have odd order, squaring them is a Galois automorphism of the common cyclotomic field. It gives $(2X^2-1)^2=2Y^2-1$, forcing $Y=1=X^2$. Odd order excludes $X=-1$. Thus only the constant frequency occurs.

Translations, independent reflections and exchange of the two left copies are transitive on each part and on each of the three edge types. The kernel distinguishes left from right under every automorphism. This proves Theorem~\ref{thm:six}.\hfill$\square$

\section{Two recoverable steps}\label{sec:base}

To make different graphs at the same degree, we vary the internal step on the left and the mixed step separately. The right step stays fixed and provides a reference cycle.

For a positive odd integer $r$ use the representatives
\[
 1\le t,b\le (r-1)/2 .
\]
We call the ordered pair $(t,b)$ \emph{permitted} if
\begin{equation}\label{eq:good}
 \gcd(r,t^2-1,b^2-1)=1.
\end{equation}
Thus no prime divisor of $r$ may see both steps congruent to $1$ or $-1$, with the signs chosen independently. Write $\good(r)$ for the number of permitted pairs.

\begin{theorem}\label{thm:base}
Let $h\ge5$ be odd, let $q$ be prime with $h-1\mid q-1$, and let $r\ge5$ be odd. Then
\[
 \num_{2h}(hqr)\ \ge\ \good(r)\ \ge\ r^2/40 .
\]
The construction below is a nut graph exactly for the permitted pairs, and two such pairs give isomorphic graphs only when equal. There is no coprimality requirement on $h,q,r$.
\end{theorem}

\subsection{Construction}
Put $x=h-1$, and let $H$ be the subgroup of order $x$ in $\F_q^\times$. It contains $-1$. A vertex consists of a label and an index $(i,z)\in\F_q\times\Z_r$. Use $x$ distinct left labels and one right label. Add the following edges, whose steps are differences of indices.
\begin{itemize}
\item Within each left label use $(u,\pm t)$ for all $u\in H$.
\item Within the right label use $(0,\pm1)$.
\item From each left label to the right label use $(0,\pm b)$.
\end{itemize}
There are no edges between distinct left labels. Every vertex has $2x$ left neighbours and two right neighbours. Thus the graph is $2h$-regular, and the vector with value $1$ on the left and $-x$ on the right belongs to its kernel.

Translations, multiplication of $i$ by elements of $H$, negation of $z$ and all permutations of the left labels preserve adjacency. They act transitively on each side and on each edge type, since the multipliers and signs are transitive on its steps. When the kernel is a line the profile $1,-x$ prevents any merging by the full group.

If a prime $p\mid r$ violates~\eqref{eq:good}, multiply the profile by any function of $z\bmod p$. Each pair of opposite steps sees $z-1,z+1$ modulo $p$, so the row sums still vanish. In particular one may take a nonzero function vanishing at some residue. This proves necessity, and will work unchanged in the next construction.

\subsection{Kernel test without coprimality}\label{sec:average}
Use the characters of the finite abelian index group. Put $\zeta_s=\exp(2\pi\ii/s)$. At frequency $(j,k)$ write $\theta=2\pi k/r$ and set
\[
 A=\frac1x\sum_{u\in H}\cos(2\pi j u/q+t\theta),\qquad
 B=\cos\theta,\qquad C=\cos(b\theta).
\]
The left operator on a single label has eigenvalue $2xA$. Indeed, $xA=\cos(t\theta)\sum_{u\in H}\zeta_q^{ju}$ by the sign symmetry of $H$. This number is nonzero. The cosine is nonzero by odd order. At $j=0$ the sum is $x$, while at a nonzero $j$ its vanishing would require a nonempty polynomial of degree at most $q-1$ with zero constant coefficient to be a multiple of $1+X+\cdots+X^{q-1}$.

Subtracting two left equations now shows that all left coefficients agree at this frequency. The two equations for their common value and the right coefficient have matrix
\[
 2\begin{pmatrix}xA&C\\xC&B\end{pmatrix}.
\]
The determinant vanishes precisely when
\begin{equation}\label{eq:det}
 AB=C^2 .
\end{equation}
At the zero frequency the kernel is the desired line. We exclude all other singular frequencies for a permitted pair.

Suppose~\eqref{eq:det} holds. Doubling both frequencies applies the squaring automorphism on the roots of unity of order $\operatorname{lcm}(q,r)$. Thus the identity persists through all doublings, even if $q\mid r$. Write superscripts $'$ for one doubling. The double-angle formula and the mean-square inequality give
\[
 B'=2B^2-1,\qquad C'=2C^2-1,\qquad A'\ge2A^2-1,
\]
with equality in the last relation only if all the cosines averaged in $A$ are equal.

If $k=0$ then $B=C=1$, so $A=1$ and $j=0$. Otherwise some doubling has $B'<0$. In fact doubling permutes a finite cycle of nonzero residues modulo $r$. If every cosine on the cycle were positive, each would be strictly less than one and $2B^2-1<B$ would give a strict decrease around the cycle. Zero is impossible. At the step with $B'<0$ we obtain
\[
 (C')^2=A'B'\le (2A^2-1)(2B^2-1)
             =(C')^2-2(A-B)^2 .
\]
Consequently $A=B$ and the averaging inequality is an equality. A nonzero $j$ gives $x\ge4$ distinct points $\zeta_q^{ju}\exp(\ii t\theta)$ on the unit circle. At most two can have a common real part. Thus $j=0$ at this step and hence from the start.

At the chosen step we have $\cos(t\theta)=\cos\theta$ and $\cos^2(b\theta)=\cos^2\theta$. Two roots of unity of odd order with equal squared real parts agree up to inversion, since their negatives have even order. Hence both $t$ and $b$ equal $\pm1$ modulo the order of $\exp(\ii\theta)$. That order is a divisor of $r$ greater than one. Any prime factor contradicts~\eqref{eq:good}. The character basis accounts for the whole kernel, and the same nullity holds over the reals.

\subsection{Recovering the ordered pair}

An isomorphism between successful graphs for fixed $h,q,r$ preserves left and right. Indeed, it must take the kernel vector to a multiple of the other one. The two values $1,-x$ have different absolute values, so the sides cannot be interchanged. The right subgraph is a union of $q$ cycles of length $r$. Each map on a cycle takes its coordinate $z$ to $\alpha\pm z$ on the image cycle.

A left vertex at $(i,z)$ has its two right neighbours at $(i,z\pm b)$. Their distance on the right cycle determines $\pm 2b$ in $\Z_r$ and hence $b$ by oddness and our half-range convention. Their modular midpoint is $(i,z)$. Thus every left vertex has a canonically associated right vertex.

Now take two left vertices with a common left neighbour and with distinct midpoints on the same right cycle. Relative to that common neighbour their second coordinates must have opposite offsets $t,-t$. Their midpoints differ by $\pm2t$. Such a pair always exists. In one left label use the vertices $(0,t),(0,-t)$ with common neighbour $(1,0)$, since $-1\in H$. As before the distance determines $t$. The count of permitted pairs in Section~\ref{sec:countsteps} will finish the proof of Theorem~\ref{thm:base}.

\begin{example}\label{ex:1445}
Take $h=q=17$ and $r=5$. Here $H=\F_{17}^{\times}$. There are $16\cdot85$ left vertices and $85$ right vertices. A left vertex sees all $16$ other first coordinates on each of two levels within its label and two right neighbours. A right vertex sees two vertices in every left label and two more on the right. Thus there are $1\,445$ vertices of degree $34$, and $32-2\cdot16=0$ checks both kinds of kernel row. Of the four step pairs only $(1,1)$ fails. Figure~\ref{fig:steps} shows how to read the two distances for $(1,2)$. Table~\ref{tab:steps} distinguishes the three graphs.
\end{example}

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(450,133)
\linethickness{.8pt}
\qbezier(98,112)(70,100)(42,88)
\qbezier(162,112)(190,100)(218,88)
\qbezier(29,70)(20,54)(11,39)
\qbezier(47,70)(56,54)(65,39)
\qbezier(215,70)(206,54)(197,39)
\qbezier(233,70)(242,54)(251,39)
\put(92,112){\framebox(76,18){\small $(1,0)$}}
\put(1,70){\tone{sea}{\framebox(76,18){\small $U=(0,1)$}}}
\put(186,70){\tone{clay}{\framebox(76,18){\small $V=(0,4)$}}}
\put(18,30){\line(1,0){44}}
\put(78,30){\line(1,0){44}}
\put(138,30){\line(1,0){44}}
\put(198,30){\line(1,0){44}}
\qbezier(10,22)(10,4)(130,4)
\qbezier(130,4)(250,4)(250,22)
\put(10,30){\tone{sea}{\ringmark\makebox(0,0){\small\bfseries 3}}}
\put(70,30){\tone{sea}{\ringmark\makebox(0,0){\small\bfseries 4}}}
\put(130,30){\ringmark\makebox(0,0){\small 0}}
\put(190,30){\tone{clay}{\ringmark\makebox(0,0){\small\bfseries 1}}}
\put(250,30){\tone{clay}{\ringmark\makebox(0,0){\small\bfseries 2}}}
\put(289,118){\makebox(0,0)[l]{\small One left label}}
\put(289,90){\makebox(0,0)[l]{\small Midpoint for $U$}}
\put(289,73){\makebox(0,0)[l]{\small $(3+4)/2=1$}}
\put(289,47){\makebox(0,0)[l]{\small Midpoint for $V$}}
\put(289,30){\makebox(0,0)[l]{\small $(1+2)/2=4$}}
\end{picture}
\end{center}
\figcap{fig:steps}{Three vertices in one left label above the right cycle at $i=0$. The circles show $z$ modulo five. The two right neighbours of $U$ are adjacent, whereas the two midpoints are distance two apart. All midpoint calculations take place in $\Z_5$.}

\begin{center}
\begin{minipage}{.91\textwidth}
\tabcap{tab:steps}{The three graphs of Example~\ref{ex:1445}. Distances are measured along the right cycle. The last column uses two left vertices with a common left neighbour and distinct midpoints on one right cycle.}
\centering
\begin{tabular}{ccc}
\hline
$(t,b)$ & Distance between right neighbours & Distance between midpoints\\
\hline
$(1,2)$ & 1 & 2\\
$(2,1)$ & 2 & 1\\
$(2,2)$ & 1 & 1\\
\hline
\end{tabular}
\end{minipage}
\end{center}

\section{A construction for every admissible degree}\label{sec:lift}

At a given odd order $n$, any admissible $d$ can be written as $2hB$ with odd $h\ge3$ dividing $n$ and $B\ge1$. For instance take $h$ to be a prime divisor of $\gcd(n,d)$. To multiply both neighbour counts by $B$ we will use an extra prime coordinate and two cosets of the same size. This also works with only two left labels.

\begin{theorem}\label{thm:lift}
Let $h\ge3$ and $r\ge5$ be odd, $B\ge1$ an integer, and $q,w$ distinct primes with
\[
 q>h,\qquad h-1\mid q-1,\qquad w>8B^2,\qquad B\mid w-1,
 \qquad \gcd(r,qw)=1.
\]
Then $\num_{2hB}(hqwr)\ge\good(r)\ge r^2/40$. For fixed auxiliary data in the construction, the nut condition is exactly~\eqref{eq:good} and different permitted pairs give nonisomorphic graphs.
\end{theorem}

\subsection{Steps and symmetries}
Again take $x=h-1$ and $H\le\F_q^\times$ of order $x$. Let $U\le\F_w^\times$ have order $B$. These subgroups exist by cyclicity of the multiplicative groups. Choose $\lambda\in\F_w^\times$ outside $U\cup(-U)$, possible since $w-1>2B$. Use $x$ left labels and one right label with indices $(i,z,a)\in\F_q\times\Z_r\times\F_w$. The complete list of steps is
\begin{equation}\label{eq:steps}
\begin{array}{ll}
 \text{within each left label}& (u,t,v),\ (-u,-t,-v),\\
 \text{on the right}&(0,1,v),\ (0,-1,-v),\\
 \text{from each left label to the right}&(0,b,\lambda v),\ (0,-b,-\lambda v),
\end{array}
\qquad u\in H,\ v\in U .
\end{equation}
The sign reverses the entire step. The two choices give different second coordinates, even when $-1\in U$. Each vertex has $2xB$ left neighbours and $2B$ right neighbours. The same profile $1,-x$ therefore works, and a forbidden pair gives the additional kernel vectors of Section~\ref{sec:base}.

Use translations, permutations of the left labels, multiplication in the first coordinate by $H$, multiplication in the last by $U$ and simultaneous negation of the three coordinates. These maps take any vertex to any other on the same side. They are also transitive on each edge type, by the three rows of~\eqref{eq:steps}. As before, nullity one suffices to ensure that these are the orbits of the full group.

\subsection{Separating the prime coordinates}
We will use a simple fact about cyclotomic relations. For a prime $p\nmid m$, suppose
\[
 \sum\nolimits_{a=0}^{p-1} c_a \zeta_p^{ja}=0,\qquad
 j\ne0\bmod p,\qquad c_a\in\mathbb Q(\zeta_m).
\]
All the $c_a$ are equal. Indeed the field generated by the two roots is $\mathbb Q(\zeta_{mp})$, of relative degree $\varphi(mp)/\varphi(m)=p-1$. Thus the minimal polynomial of $\zeta_p^j$ over the coefficient field is $1+X+\cdots+X^{p-1}$. In particular a missing exponent forces all coefficients to vanish.

At frequency $(i',k,j)$ use $\theta=2\pi k/r$ and set
\[
 A=\sum_{u\in H}\zeta_q^{i'u},\qquad
 E_s(j)=\sum_{v\in U}
    \left(e^{\ii s\theta}\zeta_w^{jv}+e^{-\ii s\theta}\zeta_w^{-jv}\right).
\]
Here $A$ is real by $H=-H$. It never vanishes, by the argument of Section~\ref{sec:average}. Each $E_s(j)$ is nonzero. At $j=0$ it is $2B\cos(s\theta)\ne0$. If it vanished for $j\ne0$, the preceding fact with $p=w,m=r$ would force all the coefficients to vanish since there are at most $2B<w$ exponents. Setting $j=0$ would then contradict the value just found.

The first row of~\eqref{eq:steps} has eigenvalue $A E_t(j)$ on each left label. Thus the left coefficients are all equal in a kernel vector. The remaining matrix and its singularity condition are
\begin{equation}\label{eq:newdet}
 \begin{pmatrix}A E_t(j)&E_b(\lambda j)\\
                 xE_b(\lambda j)&E_1(j)\end{pmatrix},
 \qquad
 A E_t(j) E_1(j)=x E_b(\lambda j)^2.
\end{equation}
Assume this condition holds. A nonzero $i'$ would give a relation in $\zeta_q^{i'}$ over $\mathbb Q(\zeta_{rw})$ supported on $H\cup\{0\}$. This set has size $h<q$, and the coefficients on $H$ are nonzero. Therefore $i'=0$ and $A=x$.

Cancel $x$ in~\eqref{eq:newdet}. Each product of two $E$ terms has at most $4B^2$ exponents of $\zeta_w^j$. Hence if $j\ne0$ the difference of the products has a missing exponent by $w>8B^2$. Again we can set $j=0$. We conclude in either case that
\[
 \cos(t\theta)\cos\theta=\cos^2(b\theta).
\]
Applying the doubling automorphism and subtracting as in Section~\ref{sec:average} gives $\cos(t\theta)=\cos\theta$ directly. For a permitted pair it follows as before that $k=0$.

Return to the original $j$. At $k=0$ equation~\eqref{eq:newdet} equates the squares of the two sums on the signed sets $\pm U$ and $\pm\lambda U$, counting multiplicities. If $j\ne0$, equality of the sums up to sign gives a relation missing exponent zero. The supports are disjoint by the choice of $\lambda$, so the coefficients cannot all vanish. Thus $j=0$. The zero frequency in~\eqref{eq:newdet} now gives exactly the line generated by the profile.

This last separation has a purpose. If we had used $\lambda=1$, multiplying the profile by any function of the last coordinate would give zero neighbour sums. Merely replicating all three sets of steps in the same way can destroy the nut property.

\subsection{Reading the step on the right}
Consider any isomorphism between successes for fixed $h,q,w,r,B,H,U,\lambda$, with step pairs $(t,b)$ and $(t',b')$. The kernel again forces side preservation. A right vertex now has $2B$ right neighbours, and the original cycles need not be visible. We recover their second coordinate up to translation and sign.

On the right slice $i=0$, write $f(z,a)$ for the second coordinate of the image. Along any right edge this coordinate changes by $1$ or $-1$. At each vertex exactly $B$ steps give each increment, since the isomorphism maps its right neighbours bijectively onto all the right neighbours of the image.

Let $\delta=(1,1)$ in the $(z,a)$ coordinates. This is a right step since $1\in U$. At a vertex $v$ suppose the increment for $\delta$ is $c=\pm1$. If a right step $d$ has increment $c$ at $v+\delta$, the two walks from $v$ to $v+\delta+d$, in either order, project onto walks from $f(v)$ to $f(v)+2c$ on the $r$-cycle. Their only possible intermediate coordinate is $f(v)+c$ since $r\ge5$. Hence $d$ already had increment $c$ at $v$. The two sets of steps with increment $c$ have the same size $B$, so they are equal. In particular $\delta$ retains increment $c$ at $v+\delta$.

Iteration gives the same increment around the entire slice, since $\delta$ generates $\Z_r\times\F_w$ additively by coprimality. It follows that
\[
 f(z,a)=\alpha+cz .
\]
This proof also covers $B=1$.

For a left vertex with $i=0$, its right neighbours at $(0,z\pm b,a\pm\lambda)$, taking matching signs, have image coordinates $\alpha+cz\pm cb$. These distinct residues must be the two possible residues about the image vertex at offset $\pm b'$. Taking the midpoint gives $\alpha+cz$ as the image vertex's second coordinate. The half-range convention gives $b'=b$.

Finally, a left vertex at $(1,0,0)$ has same-label neighbours at $(0,t,1)$ and $(0,-t,-1)$, using $-1,1\in H$ and $1\in U$. Their image coordinates are $\alpha\pm ct$. The same argument gives $t'=t$. This completes the isomorphism argument in Theorem~\ref{thm:lift}.

\newpage
\section{Counting the graphs in each construction}\label{sec:countsteps}
\begin{lemma}\label{lem:count}
For every positive odd $r$ the number of permitted pairs is
\begin{equation}\label{eq:formula}
 \good(r)=\frac14\Bigl(r^2\prod_{p\mid r}\left(1-\frac4{p^2}\right)-2r+1\Bigr)
 \ \ge\ \frac{(r-1)(r-3)}{12},
\end{equation}
where the product is over distinct primes. In particular $\good(r)\ge r^2/40$ for $r\ge5$.
\end{lemma}
\begin{proof}
Start with all residue pairs modulo $r$. At any $p^e\parallel r$, the four pairs $(\pm1,\pm1)$ modulo $p$ are forbidden, with $p^{2e-2}$ lifts each. The Chinese remainder theorem gives the product in~\eqref{eq:formula} times $r^2$. Both coordinate axes have survived, so remove $2r-1$ pairs. Neither remaining coordinate is fixed by negation. Each orbit of the two independent sign changes has four elements and one representative in the prescribed range.

Including all odd integers from three through $r$ in the product can only decrease it, and
\[
 \prod_{\substack{3\le j\le r\\ j\ {\rm odd}}}
   \frac{(j-2)(j+2)}{j^2}=\frac{r+2}{3r}.
\]
Substituting gives the first bound. For $r\ge5$, $r-1\ge4r/5$ and $r-3\ge2r/5$, giving the second.
\end{proof}

For example, at $r=9$ the formula gives seven pairs. The choice $(4,2)$ fails already modulo three, with opposite signs in the two coordinates. Testing only whether both steps are $\pm1$ modulo nine would miss this failure.

For fixed auxiliary data in either construction, the kernel test and recovery prove that the permitted pairs give exactly $\good(r)$ isomorphism classes \emph{within that family}. This finishes Theorems~\ref{thm:base} and~\ref{thm:lift}. For $h=q=17$ and $r=5$ it recovers the three examples in Table~\ref{tab:steps}.

\section{Typical odd orders}\label{sec:typ}

The essential counting point is to keep the auxiliary primes bounded while the graph order grows. This leaves a fixed positive fraction of the order in the coordinate of length $r$.

\begin{lemma}\label{lem:supply}
Fix integers $m\ge1$ and $T\ge1$. Given $\eta>0$, one can choose $U>T$ so that, for every sufficiently large $X$, all but at most $\eta X$ of the first $X$ odd numbers $n$ have two distinct prime divisors $q,w$ with
\[
 T<q<w\le U,\qquad q\equiv w\equiv1\pmod m,\qquad q^2\nmid n,\quad w^2\nmid n .
\]
\end{lemma}
\begin{proof}
The sum of $1/p$ over primes $p\equiv1\bmod m$ diverges, for example by the prime number theorem for fixed progressions~\cite[Section~2]{pnt} and partial summation. For a finite set $S$ of odd primes from this progression above $T$, the limiting proportion of odd $n$ for which no $p\in S$ divides $n$ exactly once is
\[
  \prod_{p\in S}\left(1-\frac1p+\frac1{p^2}\right).
\]
Indeed, $p-1$ of the $p^2$ residues have valuation one. The moduli are coprime, and the odd numbers are equidistributed modulo their product. Since $1/p-1/p^2\ge1/(2p)$, the product can be made smaller than $\eta/4$. Choose a second such set entirely above the first one. The two failure proportions are each below $\eta/2$ for all large $X$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:typ}]
First fix a cutoff $E\ge1$. Use Lemma~\ref{lem:supply} with $m=E!$, $T=8E^2+E+1$ and tolerance $\varepsilon/3$. Suppose $n$ has the two divisors supplied by the lemma. They will serve simultaneously for every admissible $d\le E$. Write $d=2hB$ with $h$ an odd prime dividing $n$. Then $h,B\le E$, so $h-1$ and $B$ divide $E!$. The integer $r=n/(hqw)$ is odd and coprime to $qw$. We have $r\ge n/(EU^2)$, so $r\ge5$ for all sufficiently large $n$. Theorem~\ref{thm:lift} yields the common bound
\begin{equation}\label{eq:constant}
 \num_d(n)\ \ge\ \frac{n^2}{40 E^2 U^4}.
\end{equation}
The finitely many small $n$ contribute at most $\varepsilon X/3$ further exceptions for $X$ sufficiently large.

To select $E$, first take $T_0$ so that all but at most $\varepsilon X/3$ of the first $X$ odd numbers have a prime divisor at most $T_0$ for all large $X$. This is another application of Lemma~\ref{lem:supply}, with $m=1$. Take
\[
 E=\max\{1,D,2T_0,2T_0(L+k)\}.
\]
For a remaining order, put $p=\least(n)$. The least admissible degree is $2p$, and the $k$ distinct degrees $2p(L+j)$ for $1\le j\le k$ are all admissible and greater than $L$. They and $2p$ are at most $E$. Now~\eqref{eq:constant} and the necessary condition~\eqref{eq:admissible} give all three assertions with $c=1/(40E^2U^4)$.
\end{proof}

The same argument is useful within a progression. For fixed odd $h\ge3$ and $B\ge1$, the degree $2hB$ is admissible at every odd multiple of $h$. Among orders $hn$ with $n$ one of the first $X$ odd numbers, apply Theorem~\ref{thm:typ} to the first $hX$ odd numbers with tolerance $\varepsilon/h$ and cutoff $2hB$. Apart from at most $\varepsilon X$ exceptions, $\num_{2hB}(hn)\ge c(hn)^2$ for some common $c>0$.

\section{Limiting frequencies}

\begin{proof}[Proof of Corollary~\ref{cor:frequencies}]
For positive even $d$, the first assertion of Theorem~\ref{thm:typ} reduces the existence question to $\gcd(n,d)>1$ apart from a set of density zero. Among the $d/2$ odd residues modulo $d$, exactly $\varphi(d)$ are coprime to $d$, proving~\eqref{eq:each}. If $d$ has an odd prime factor and is even, the density is positive. This and~\eqref{eq:admissible} settle the list of degrees.

The second assertion gives $M(n)>2D$ exactly when $\least(n)>D$, apart from a set of density zero. This amounts to coprimality with $D!$, giving~\eqref{eq:tail}. The exceptional set is still negligible along odd multiples of any fixed odd prime $p$. On this progression $\least(pn)=p$ exactly when $\gcd(n,(p-1)!)=1$, proving~\eqref{eq:fixed}.
\end{proof}

Taking $p=17$ gives
\[
 \Pr(M(17n)=34)
 =\frac23\cdot\frac45\cdot\frac67\cdot\frac{10}{11}\cdot\frac{12}{13}
 =\frac{384}{1001}.
\]
This sample includes the multiples of $17^2$. It places no primality condition on $n$.

\begin{theorem}\label{thm:patterns}
Fix $D\ge1$ and a finite list of orders
\[
 n_j(i)=2(a_j+b_ji)+1,\qquad a_j\ge0,\quad b_j\ge1,
\]
with integral parameters. Test any Boolean condition on the entries of the table
\[
 \bigl[\,\num_d(n_j(i))>0\,\bigr]_{j,\ 1\le d\le D}.
\]
As $i$ ranges from $0$ to $X-1$, the limiting frequency is the fraction of $0\le i<D!$ passing the same test with every entry replaced by admissibility~\eqref{eq:admissible}.
\end{theorem}
\begin{proof}
Along each fixed linear form any set of odd orders of density zero is hit $o(X)$ times, by injectivity and the bound $n_j(i)=O(X)$ for $i<X$. By Theorem~\ref{thm:typ} the entire table thus agrees with its arithmetic version except at $o(X)$ indices. The latter table has period $D!$ since every tested $d$ divides $D!$. Counting whole periods and a bounded remainder proves the assertion.
\end{proof}

\begin{example}\label{ex:two}
Take consecutive odd orders $n=2i+1$ and $n+2$. For a degree at most ten the arithmetic test at either order is divisibility by three or five. Each order separately passes with probability $7/15$. Both pass only when opposite primes work on the two orders. The possibilities are
\[
 \begin{array}{c|cc}
 n\bmod 15 & \text{degree at }n & \text{degree at }n+2\\\hline
 3 & 6 & 10\\
 10& 10 & 6
 \end{array}
\]
for the arithmetic table. Thus the limiting probability that each admits a degree at most ten is $2/15$, different from $(7/15)^2$. The modulus $15$ suffices here because only the primes three and five matter. For example, at $n=3$ the first row describes the divisibility test alone.
\end{example}

\section{Concluding remarks}
The smallest degree already illustrates a difference between a density statement and an order-by-order classification. At degree six the multiples $3p$ with $p$ prime disappear from the limiting frequency but account for infinitely many exceptions. A next question is which odd multiples of five occur at degree ten. The bounds here also leave open how many examples outside the two constructions can occur at a given degree.

The results concern regular graphs. A missing regular degree gives no obstruction to a graph whose vertex orbits have different degrees. In particular, the frequency result along multiples of seventeen does not decide existence at every individual order $17p$ in Conjecture~24.

\section*{Verification}
Lean~4.36.0 checks the degree restrictions, the constructions, the real kernels, the full orbits, the isomorphism arguments, the counts and the limiting results. The specification in \href{\paperlink/formal/NutDegreeSpec.lean}{\texttt{formal/NutDegreeSpec.lean}} writes out the graph and sampling conditions independently. The proofs for arbitrary orders require no search.

See \href{\paperlink/Statement.lean}{\texttt{Statement.lean}} for the theorem statements and the \href{\paperlink/checks/README.md}{reproduction guide} for the Lean replay and the separate checks on finite examples. Run \href{\paperlink/checks/verify.py}{\texttt{python3 checks/verify.py}} in \texttt{problems/033-regular-nut-graphs-odd-order} for the latter. The source archive is at
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/regular-nut-graphs-odd-order-v1.0.0}
\par\smallskip\noindent{\ttfamily\footnotesize\href{\releaseurl}{\releaseurl}\par}

\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards. OpenAI Codex developed the constructions and arguments, wrote the Lean formalization and checking programs, ran the checks and drafted the paper.

\newpage
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}